\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\title{Prufer Codes and Cayley's Formula: A Self-Contained, Zero-Import Lean~4 Formalization}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{PruferCayley.lean}, namespace \texttt{PruferCayley}) of labeled trees, Prufer codes, and Cayley's formula on finite vertex sets $\mathrm{Fin}\,n$ for $n \ge 2$. Built entirely over Lean's core library without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, the formalization machine-checks: (i) simple undirected graphs, exact induced degree and edge counts, the Handshaking Lemma $\sum_{u \in V} \deg_V(u) = 2|E(V)|$, and a verified breadth-first reachability procedure; (ii) the equivalence between bridge-acyclicity (every edge is a cut-edge) and the absence of simple cycles of length at least~$3$; (iii) the extremal edge bounds for connected graphs ($|V| \le |E| + 1$) and acyclic graphs ($|E| + 1 \le |V|$), yielding the full two-of-three characterizations of trees (connected and $|E| = |V| - 1$, acyclic and $|E| = |V| - 1$, connected and acyclic); (iv) existence of at least two distinct leaves in every tree with $|V| \ge 2$, together with leaf removal and leaf attachment stability; (v) explicit recursive Prufer encoding and decoding generalized to arbitrary duplicate-free vertex lists and wrapped into mutually inverse maps between labeled trees on $\mathrm{Fin}\,n$ and codes $\mathrm{Fin}(n-2) \to \mathrm{Fin}\,n$, accompanied by the exact degree-multiplicity formula $\deg_T(v) = \mathrm{mult}_c(v) + 1$ for both encoder and decoder; (vi) existence of a tree realizing every valid degree sequence ($d(v) \ge 1$, $\sum_v d(v) = 2(n-1)$) and the characterization of labeled stars as trees with constant Prufer code; and (vii) constructive, duplicate-free enumeration of all labeled graphs and trees on $\mathrm{Fin}\,n$, culminating in Cayley's formula $|T_n| = n^{n-2}$ ($n \ge 2$) and its small-case corollaries for $n = 2, 3, 4, 5$. All 38 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Cayley's formula states that for every integer $n \ge 2$, the number of labeled trees on $n$ vertices is $n^{n-2}$ \cite{cayley1889}. Among its many proofs \cite{aigner2018}, Heinz Prufer's 1918 encoding \cite{prufer1918} stands out for being wholly constructive: it establishes an explicit bijection between labeled trees on $\{0, 1, \ldots, n - 1\}$ and sequences in $\{0, 1, \ldots, n - 1\}^{n-2}$ while simultaneously recording every vertex's degree via its multiplicity in the code.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{PruferCayley.lean}, namespace \texttt{PruferCayley}, 3{,}308 lines, 150{,}222 bytes). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 38 declarations are archived in \texttt{anc/verification.log}.

\section{Simple Graphs, the Handshaking Lemma, and Reachability}

We model a simple undirected graph on vertex set $\mathrm{Fin}\,n$ as a structure \texttt{SimpleGraph n} carrying a Boolean adjacency relation $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$ together with proofs of symmetry and looplessness. Extensionality (\texttt{SimpleGraph.ext}) follows from function extensionality, and adjacency forces distinct endpoints (\texttt{SimpleGraph.adj\_ne}).

To streamline induction on vertex removal during Prufer encoding and decoding, all core graph notions are parameterized by an arbitrary vertex list $V : \mathrm{List}(\mathrm{Fin}\,n)$:
\begin{itemize}
\item The induced degree $\deg_V(u)$ (\texttt{degOn g V u}) is the length of $V$ filtered by adjacency to~$u$, and $\mathrm{degSumOn}(g, V) = \sum_{u \in V} \deg_V(u)$.
\item The canonical undirected edge list \texttt{edgesOn g V} enumerates all pairs $(u, v) \in V \times V$ with $u < v$ and $g.\mathrm{adj}(u, v) = \mathrm{true}$; we write $|E_V(g)| := \mathrm{numEdgesOn}(g, V)$.
\item Two graphs agree on $V$ (\texttt{AgreeOn g1 g2 V}) if their adjacency relations coincide on all pairs $(u, v) \in V \times V$.
\end{itemize}

\begin{theorem}[Handshaking Lemma]
For every simple graph $g$ on $\mathrm{Fin}\,n$ and every list $V : \mathrm{List}(\mathrm{Fin}\,n)$,
\[
\sum_{u \in V} \deg_V(u) = 2\,|E_V(g)| \qquad (\texttt{degSumOn\_eq\_two\_mul\_numEdgesOn}),
\]
and consequently $\mathrm{degSumOn}(g, V)$ is even (\texttt{degSumOn\_even}).
\end{theorem}
\begin{proof}
Looplessness splits each degree $\deg_V(u)$ into neighbors $v$ with $u < v$ and neighbors $v$ with $v < u$. Symmetry and a double-filter summation swap (\texttt{double\_filter\_swap}) equate the two totals, and the $u < v$ total equals $|E_V(g)|$.
\end{proof}

From the Handshaking Lemma we derive clean edge-deletion and vertex-partition identities: removing a vertex $a \in V$ drops the edge count by $\deg_V(a)$ (\texttt{numEdgesOn\_erase}), deleting a single edge $\{a, b\}$ reduces $|E_V(g)|$ by~$1$ (\texttt{delEdge\_numEdgesOn}), and partitioning $V$ by a predicate $p$ with no crossing edges splits $|E_V(g)|$ additively (\texttt{numEdgesOn\_partition}).

Reachability inside $V$ is defined inductively as \texttt{ReachableIn g V u v}, with reflexivity, symmetry, transitivity, and monotonicity in both graph and vertex list. We pair this propositional relation with a computable bounded breadth-first iteration \texttt{reachableBool g V u v} running for $|V|$ rounds.

\begin{theorem}[Correctness of BFS Reachability and Tree Predicates]
For every simple graph $g$ on $\mathrm{Fin}\,n$ and every duplicate-free list $V$:
\begin{enumerate}
\item For all $u \in V$ and $v \in \mathrm{Fin}\,n$, $\mathrm{reachableBool}(g, V, u, v) = \mathrm{true} \iff \mathrm{ReachableIn}(g, V, u, v)$ (\texttt{reachableBool\_iff}).
\item The Boolean predicates \texttt{isConnectedBool}, \texttt{isAcyclicBool}, and \texttt{isTreeBool} faithfully decide \texttt{ConnectedOn}, \texttt{IsAcyclicOn}, and \texttt{IsTreeOn} (\texttt{isConnectedBool\_iff}, \texttt{isAcyclicBool\_iff}, \texttt{isTreeBool\_iff}).
\end{enumerate}
\end{theorem}
\begin{proof}
By induction on the iteration count $k$, if $|V| \le |S| + k$ then the $k$-fold expansion \texttt{reachIter g V k S} is either already closed under adjacency or strictly increases in length, so $|V|$ steps always produce a closed reachable set containing $u$. Conversely, every element added by \texttt{reachStep} is reachable in one additional step.
\end{proof}

\section{Acyclicity, Tree Characterizations, and Leaves}

Following the bridge characterization of forests, we define $g$ to be \emph{acyclic on $V$} (\texttt{IsAcyclicOn g V}) if for every edge $\{u, v\}$ with $u, v \in V$, the endpoints $u$ and $v$ are not reachable from each other in the graph \texttt{delEdge g u v} obtained by deleting $\{u, v\}$. A \emph{simple cycle} on $V$ (\texttt{IsCycleOn g V cyc}) is a duplicate-free list $\mathrm{cyc}$ of length at least~$3$ contained in $V$ such that consecutive entries (modulo $|\mathrm{cyc}|$) are adjacent in $g$.

\begin{theorem}[Cycle Characterization of Acyclicity]
A simple graph $g$ is bridge-acyclic on $V$ if and only if $V$ contains no simple cycle of length at least~$3$ (\texttt{isAcyclicOn\_iff\_no\_cycle}).
\end{theorem}
\begin{proof}
Given a simple cycle $\mathrm{cyc}$ with initial edge $\{u, v\} = \{\mathrm{cyc}[0], \mathrm{cyc}[1]\}$, traversing $\mathrm{cyc}$ in reverse from index~$0$ through $|\mathrm{cyc}| - 1$ down to~$1$ avoids $\{u, v\}$ (by duplicate-freeness) and connects $u$ to $v$ in \texttt{delEdge g u v}. Conversely, given an edge $\{u, v\}$ with $u$ reachable from $v$ in \texttt{delEdge g u v}, trimming any repeated vertices produces a duplicate-free path (\texttt{reachable\_has\_simple\_path}) of length at least~$3$ whose closure via $\{v, u\}$ is a simple cycle.
\end{proof}

Define a \emph{tree on $V$} (\texttt{IsTreeOn g V}) as a duplicate-free, nonempty list $V$ on which $g$ is both connected and acyclic.

\begin{theorem}[Edge Bounds and Equivalent Tree Characterizations]
Let $g$ be a simple graph on $\mathrm{Fin}\,n$ and let $V$ be a duplicate-free, nonempty vertex list.
\begin{enumerate}
\item If $g$ is connected on $V$, then $|V| \le |E_V(g)| + 1$ (\texttt{connected\_numEdges\_ge}).
\item If $g$ is acyclic on $V$, then $|E_V(g)| + 1 \le |V|$ (\texttt{acyclic\_numEdges\_le}).
\item If $g$ is a tree on $V$, then $|E_V(g)| + 1 = |V|$ (\texttt{tree\_numEdges\_eq}) and $\sum_{u \in V} \deg_V(u) = 2(|V| - 1)$ (\texttt{tree\_deg\_sum}).
\item $g$ is a tree on $V$ if and only if $g$ is connected on $V$ and $|E_V(g)| + 1 = |V|$ (\texttt{tree\_iff\_connected\_numEdges}).
\item $g$ is a tree on $V$ if and only if $g$ is acyclic on $V$ and $|E_V(g)| + 1 = |V|$ (\texttt{tree\_iff\_acyclic\_numEdges}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), start from a singleton subset $S = [u]$ and repeatedly add a vertex $y \in V \setminus S$ adjacent to some vertex in $S$; each step raises $|S|$ by~$1$ and raises $|E_S(g)|$ by at least~$1$. For~(2), induct strongly on $|V|$ (generalized over $g$): if $V$ is disconnected, split into a BFS component and its complement; if $V$ is connected with $|V| \ge 2$, delete any edge $\{u, w\}$ to split $V$ into two strictly smaller nonempty acyclic components whose edge counts sum to $|E_V(g)| - 1$. Part~(3) combines (1), (2), and the Handshaking Lemma. For~(4), if a connected graph with $|V| - 1$ edges had a non-bridge edge $\{u, v\}$, deleting it would preserve connectedness while leaving $|V| - 2$ edges, contradicting~(1). For~(5), if an acyclic graph with $|V| - 1$ edges were disconnected, splitting into a BFS component $V_1$ and complement $V_2$ would yield $|E_V(g)| \le (|V_1| - 1) + (|V_2| - 1) = |V| - 2$ by~(2), a contradiction.
\end{proof}

\begin{theorem}[Leaves and Inductive Tree Construction]
Let $g$ be a tree on a duplicate-free list $V$.
\begin{enumerate}
\item If $|V| \ge 2$, then every vertex $u \in V$ has $\deg_V(u) \ge 1$ (\texttt{tree\_deg\_pos}), and there exist two distinct leaves $u, v \in V$ with $\deg_V(u) = \deg_V(v) = 1$ (\texttt{tree\_has\_two\_leaves}; corollary \texttt{tree\_has\_leaf}).
\item If $|V| \ge 2$ and $l \in V$ satisfies $\deg_V(l) = 1$, then $g$ is a tree on $V.\mathrm{erase}(l)$ (\texttt{remove\_leaf\_isTree}).
\item If $l \notin V$, $p \in V$, and $g$ has no edges between $l$ and $V$, then adding edge $\{l, p\}$ yields a tree on $l :: V$ (\texttt{add\_leaf\_isTree}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), $\sum_{u \in V} (\deg_V(u) - 1) = |V| - 2$ with every summand nonnegative, so at least two terms vanish. Part~(2) follows immediately from \texttt{tree\_iff\_acyclic\_numEdges}, since deleting a leaf preserves acyclicity and drops both vertex and edge counts by~$1$. Part~(3) follows from \texttt{tree\_iff\_connected\_numEdges}, since attaching a new vertex to $p \in V$ preserves connectedness and increases both counts by~$1$.
\end{proof}

\section{Prufer Codes, Degree Multiplicities, and the Bijection}

We define a generic minimum-selection combinator \texttt{minSatisfying V p} returning the smallest vertex (by \texttt{.val}) in $V$ satisfying Boolean predicate $p$. Using it, the recursive encoder and decoder operate cleanly on any duplicate-free list $V$:
\begin{itemize}
\item \texttt{encodeAux g V}: if $|V| \le 2$, return $[]$; otherwise let $l = \mathrm{minLeaf}(g, V)$ be the smallest degree-$1$ vertex in $V$, let $p = \mathrm{findNeighbor}(g, V, l)$ be its unique neighbor, and return $p :: \mathrm{encodeAux}(g, V.\mathrm{erase}(l))$.
\item \texttt{decodeEdges V code}: if $\mathrm{code} = []$ and $V = [u, v]$, return $[(u, v)]$; if $\mathrm{code} = p :: \mathrm{rest}$, let $l = \mathrm{minNotIn}(V, p :: \mathrm{rest})$ be the smallest vertex of $V$ absent from $p :: \mathrm{rest}$, and return $(l, p) :: \mathrm{decodeEdges}(V.\mathrm{erase}(l), \mathrm{rest})$.
\end{itemize}
We set $\mathrm{decodeGraph}(V, \mathrm{code}) := \mathrm{graphOfEdges}(\mathrm{decodeEdges}(V, \mathrm{code}))$. By pigeonhole principle (\texttt{minNotIn\_exists}), whenever $|\mathrm{code}| < |V|$ with $V$ duplicate-free, \texttt{minNotIn V code} is guaranteed to succeed.

\begin{theorem}[Recursive Prufer Bijection and Degree Formula]
Let $V$ be a duplicate-free list of vertices in $\mathrm{Fin}\,n$ with $|V| \ge 2$.
\begin{enumerate}
\item \textbf{Decoder validity and degrees:} For every list $\mathrm{code}$ of length $|V| - 2$ with entries in $V$, \texttt{decodeGraph V code} is a tree on $V$, and for every $v \in V$,
\[
\deg_V(v) = \mathrm{countOcc}(v, \mathrm{code}) + 1 \qquad (\texttt{decodeGraph\_isTree\_and\_deg}).
\]
\item \textbf{Encoder validity and degrees:} For every tree $g$ on $V$, \texttt{encodeAux g V} has length $|V| - 2$, all entries lie in $V$, and for every $v \in V$,
\[
\deg_V(v) = \mathrm{countOcc}(v, \mathrm{encodeAux}(g, V)) + 1 \qquad (\texttt{encodeAux\_spec}).
\]
\item \textbf{Right inverse:} For every valid $\mathrm{code}$, $\mathrm{encodeAux}(\mathrm{decodeGraph}(V, \mathrm{code}), V) = \mathrm{code}$ (\texttt{encodeAux\_decodeGraph}).
\item \textbf{Left inverse:} For every tree $g$ on $V$, \texttt{decodeGraph V (encodeAux g V)} agrees with $g$ on all pairs in $V$ (\texttt{decodeGraph\_encodeAux}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) proceeds by induction on $\mathrm{code}$ using \texttt{add\_leaf\_isTree} at each step; the newly attached vertex $l$ has degree~$1 = 0 + 1$ (since $l \notin \mathrm{code}$), vertex $p$ gains~$1$ in both degree and multiplicity, and all other vertices are unchanged. Part~(2) inducts on $|V|$ using \texttt{remove\_leaf\_isTree} and \texttt{tree\_has\_leaf}. In both~(3) and~(4), the degree-multiplicity formula establishes the key equivalence $\deg_V(v) = 1 \iff v \notin p :: \mathrm{rest}$, forcing \texttt{minLeaf} and \texttt{minNotIn} to select the exact same vertex~$l$ at every recursive step. Congruence of \texttt{encodeAux} under graph agreement (\texttt{encodeAux\_congr}) then closes~(3), while edge agreement on $V.\mathrm{erase}(l)$ plus uniqueness of $l$'s neighbor $p$ closes~(4).
\end{proof}

Specializing to $V = \mathrm{allFin}\,n$ (the canonical duplicate-free enumeration of $\mathrm{Fin}\,n$) and defining $\mathrm{IsTree}(n, g) := \mathrm{IsTreeOn}(g, \mathrm{allFin}\,n)$ and $\mathrm{PruferCode}(n) := \mathrm{Fin}(n - 2) \to \mathrm{Fin}\,n$, we convert between lists of length $n - 2$ and functions $\mathrm{Fin}(n - 2) \to \mathrm{Fin}\,n$ via mutually inverse maps \texttt{listToCode} and \texttt{codeToList}. Writing \texttt{pruferEncode} and \texttt{pruferDecode} for the induced maps, and \texttt{codeCount c v} for the multiplicity of $v$ in~$c$, we obtain:
\begin{itemize}
\item \texttt{pruferDecode\_isTree}: for all $n \ge 2$ and $c : \mathrm{PruferCode}(n)$, $\mathrm{IsTree}(n, \mathrm{pruferDecode}(c))$.
\item \texttt{pruferDecode\_deg\_eq} and \texttt{pruferEncode\_deg\_eq}: $\deg(v) = \mathrm{codeCount}(c, v) + 1$ for both directions.
\item \texttt{pruferDecode\_encode} and \texttt{pruferEncode\_decode}: $\mathrm{pruferDecode}$ and $\mathrm{pruferEncode}$ are exact two-sided inverses, and therefore both are injective (\texttt{pruferEncode\_injective}, \texttt{pruferDecode\_injective}).
\end{itemize}

\section{Cayley's Formula, Degree Sequences, and Stars}

As direct applications of the explicit bijection, we obtain two classical structural corollaries before enumerating all labeled trees.

\begin{theorem}[Realizability of Valid Degree Sequences]
For every $n \ge 2$ and every function $d : \mathrm{Fin}\,n \to \mathbb{N}$ satisfying $d(v) \ge 1$ for all $v$ and $\sum_{v \in \mathrm{Fin}\,n} d(v) = 2(n - 1)$, there exists a labeled tree $g$ on $\mathrm{Fin}\,n$ such that $\deg(v) = d(v)$ for every $v \in \mathrm{Fin}\,n$ (\texttt{exists\_tree\_of\_deg\_seq}).
\end{theorem}
\begin{proof}
Construct \texttt{codeList} by concatenating $d(v) - 1$ copies of each vertex $v \in \mathrm{Fin}\,n$. Its length is $\sum_v (d(v) - 1) = n - 2$ and $\mathrm{countOcc}(v, \mathrm{codeList}) = d(v) - 1$. Applying \texttt{pruferDecode\_isTree} and \texttt{pruferDecode\_deg\_eq} produces the desired tree.
\end{proof}

\begin{theorem}[Characterization of Labeled Stars]
Call a graph $g$ on $\mathrm{Fin}\,n$ a \emph{star centered at $c$} (\texttt{IsStar n c g}) if $g.\mathrm{adj}(u, v) = \mathrm{true} \iff (u = c \land v \ne c) \lor (v = c \land u \ne c)$. For every $n \ge 2$, $c \in \mathrm{Fin}\,n$, and labeled tree $g$ on $\mathrm{Fin}\,n$,
\[
\mathrm{IsStar}(n, c, g) \iff \mathrm{pruferEncode}(g) = (\lambda \_.\,c) \qquad (\texttt{isStar\_iff\_prufer\_const}).
\]
\end{theorem}
\begin{proof}
The star graph is connected with $n - 1$ edges, hence a tree, and every vertex $v \ne c$ has degree~$1$. By \texttt{pruferEncode\_deg\_eq}, no vertex $v \ne c$ can occur in its Prufer code, so the code is constantly~$c$. The equivalence follows immediately from \texttt{pruferDecode\_encode} and \texttt{pruferEncode\_decode}.
\end{proof}

For finite enumeration, \texttt{allPairs n} lists all pairs $(u, v) \in \mathrm{Fin}\,n \times \mathrm{Fin}\,n$ with $u < v$ without duplicates, \texttt{allSublists (allPairs n)} enumerates all edge subsets, and \texttt{allGraphs n} maps each sublist through \texttt{graphOfEdges}. Canonical edge extraction (\texttt{canonicalEdges}) provides an exact inverse, yielding a duplicate-free enumeration of every simple graph on $\mathrm{Fin}\,n$ (\texttt{mem\_allGraphs}, \texttt{nodup\_allGraphs}) and a lawful Boolean equality instance on \texttt{SimpleGraph n}. Filtering by \texttt{isTreeBool} defines \texttt{allTrees n}, satisfying $g \in \mathrm{allTrees}(n) \iff \mathrm{IsTree}(n, g)$ (\texttt{mem\_allTrees\_iff}) and duplicate-freeness (\texttt{nodup\_allTrees}). Likewise, \texttt{allCodeLists n} enumerates all lists of length $n - 2$ over $\mathrm{Fin}\,n$ without duplicates and has exact length $n^{n-2}$ (\texttt{length\_allCodeLists}).

\begin{theorem}[Cayley's Formula]
For every natural number $n \ge 2$,
\[
|\mathrm{allTrees}(n)| = n^{n - 2} \qquad (\texttt{cayley\_formula}),
\]
and every labeled tree on $\mathrm{Fin}\,n$ has exactly $n - 1$ edges (\texttt{labeledTree\_numEdges\_eq}). In particular, $|\mathrm{allTrees}(2)| = 1$ (\texttt{cayley\_two}), $|\mathrm{allTrees}(3)| = 3$ (\texttt{cayley\_three}), $|\mathrm{allTrees}(4)| = 16$ (\texttt{cayley\_four}), and $|\mathrm{allTrees}(5)| = 125$ (\texttt{cayley\_five}).
\end{theorem}
\begin{proof}
The maps \texttt{encodeAux}$(\cdot, \mathrm{allFin}\,n)$ and \texttt{decodeGraph}$(\mathrm{allFin}\,n, \cdot)$ form a mutual bijection between the duplicate-free lists \texttt{allTrees n} and \texttt{allCodeLists n} by \texttt{encodeAux\_spec}, \texttt{decodeGraph\_isTree}, \texttt{decodeGraph\_encodeAux}, and \texttt{encodeAux\_decodeGraph}. Applying the list-bijection cardinality theorem \texttt{list\_length\_eq\_of\_bij} together with \texttt{length\_allCodeLists} yields $|\mathrm{allTrees}(n)| = n^{n-2}$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{PruferCayley.lean} (3{,}308 lines, 150{,}222 bytes) were verified by Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Every one of the 38 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log} depends solely on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Table~\ref{tab:axioms} lists all 38 audited declarations.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Handshaking Lemma & \texttt{degSumOn\_eq\_two\_mul\_numEdgesOn} & \texttt{propext, Classical.choice, Quot.sound} \\
Degree-sum parity & \texttt{degSumOn\_even} & \texttt{propext, Classical.choice, Quot.sound} \\
BFS reachability iff & \texttt{reachableBool\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Connectedness check iff & \texttt{isConnectedBool\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Acyclicity check iff & \texttt{isAcyclicBool\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Tree check iff & \texttt{isTreeBool\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Bridge-acyclic iff no cycle & \texttt{isAcyclicOn\_iff\_no\_cycle} & \texttt{propext, Classical.choice, Quot.sound} \\
Connected edge lower bound & \texttt{connected\_numEdges\_ge} & \texttt{propext, Classical.choice, Quot.sound} \\
Acyclic edge upper bound & \texttt{acyclic\_numEdges\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Tree edge count $|E|+1=|V|$ & \texttt{tree\_numEdges\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Tree degree sum $2(|V|-1)$ & \texttt{tree\_deg\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
Tree iff connected, $|V|-1$ edges & \texttt{tree\_iff\_connected\_numEdges} & \texttt{propext, Classical.choice, Quot.sound} \\
Tree iff acyclic, $|V|-1$ edges & \texttt{tree\_iff\_acyclic\_numEdges} & \texttt{propext, Classical.choice, Quot.sound} \\
Two distinct leaves in trees & \texttt{tree\_has\_two\_leaves} & \texttt{propext, Classical.choice, Quot.sound} \\
Existence of a leaf & \texttt{tree\_has\_leaf} & \texttt{propext, Classical.choice, Quot.sound} \\
Removing a leaf preserves trees & \texttt{remove\_leaf\_isTree} & \texttt{propext, Classical.choice, Quot.sound} \\
Adding a leaf preserves trees & \texttt{add\_leaf\_isTree} & \texttt{propext, Classical.choice, Quot.sound} \\
Decoder tree \& degree formula & \texttt{decodeGraph\_isTree\_and\_deg} & \texttt{propext, Classical.choice, Quot.sound} \\
Encoder length \& degree formula & \texttt{encodeAux\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Recursive right inverse & \texttt{encodeAux\_decodeGraph} & \texttt{propext, Classical.choice, Quot.sound} \\
Recursive left inverse & \texttt{decodeGraph\_encodeAux} & \texttt{propext, Classical.choice, Quot.sound} \\
Decoded code is a tree & \texttt{pruferDecode\_isTree} & \texttt{propext, Classical.choice, Quot.sound} \\
Decoder degree multiplicity & \texttt{pruferDecode\_deg\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Encoder degree multiplicity & \texttt{pruferEncode\_deg\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Left inverse on $\mathrm{Fin}(n-2)\to\mathrm{Fin}\,n$ & \texttt{pruferDecode\_encode} & \texttt{propext, Classical.choice, Quot.sound} \\
Right inverse on $\mathrm{Fin}(n-2)\to\mathrm{Fin}\,n$ & \texttt{pruferEncode\_decode} & \texttt{propext, Classical.choice, Quot.sound} \\
Injectivity of encoding & \texttt{pruferEncode\_injective} & \texttt{propext, Classical.choice, Quot.sound} \\
Injectivity of decoding & \texttt{pruferDecode\_injective} & \texttt{propext, Classical.choice, Quot.sound} \\
Degree-sequence realization & \texttt{exists\_tree\_of\_deg\_seq} & \texttt{propext, Classical.choice, Quot.sound} \\
Star iff constant Prufer code & \texttt{isStar\_iff\_prufer\_const} & \texttt{propext, Classical.choice, Quot.sound} \\
Membership in \texttt{allTrees n} & \texttt{mem\_allTrees\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
No duplicates in \texttt{allTrees n} & \texttt{nodup\_allTrees} & \texttt{propext, Classical.choice, Quot.sound} \\
Cayley's formula $|T_n|=n^{n-2}$ & \texttt{cayley\_formula} & \texttt{propext, Classical.choice, Quot.sound} \\
Labeled tree has $n-1$ edges & \texttt{labeledTree\_numEdges\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Small case $n=2$ ($|T_2|=1$) & \texttt{cayley\_two} & \texttt{propext, Classical.choice, Quot.sound} \\
Small case $n=3$ ($|T_3|=3$) & \texttt{cayley\_three} & \texttt{propext, Classical.choice, Quot.sound} \\
Small case $n=4$ ($|T_4|=16$) & \texttt{cayley\_four} & \texttt{propext, Classical.choice, Quot.sound} \\
Small case $n=5$ ($|T_5|=125$) & \texttt{cayley\_five} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 38 \texttt{\#print axioms} declarations in \texttt{PruferCayley.lean} (namespace \texttt{PruferCayley}; verbatim transcript in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization (\texttt{PruferCayley.lean}) and this LaTeX manuscript (\texttt{main.tex}) were generated with AI assistance (Google Gemini via Antigravity) under contributor Jaden Wong, with no human author claimed and no human understanding claimed, and independently machine-checked by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}